\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{aliascnt}

\usepackage{booktabs,tabularx,array,longtable}
\usepackage{float}
\usepackage{graphicx}
\usepackage{tikz}
\usepackage{enumitem}

\usepackage{natbib}
\usepackage{xurl}
\usepackage[
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=blue!55!black,
  urlcolor=blue!55!black
]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\usepackage{algorithm}
\usepackage{algpseudocode}

\hypersetup{
  pdftitle={Counting abundant numbers up to 10^16},
  pdfauthor={Mark Kim}
}

\crefname{theorem}{theorem}{theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{remark}{remark}{remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{example}{example}{examples}
\Crefname{example}{Example}{Examples}
\crefname{section}{section}{sections}
\Crefname{section}{Section}{Sections}
\crefname{subsection}{section}{sections}
\Crefname{subsection}{Section}{Sections}
\crefname{figure}{figure}{figures}
\Crefname{figure}{Figure}{Figures}
\crefname{table}{table}{tables}
\Crefname{table}{Table}{Tables}
\crefname{appendix}{appendix}{appendices}
\Crefname{appendix}{Appendix}{Appendices}

\newtheorem{theorem}{Theorem}[section]

\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}

\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}

\newaliascnt{corollary}{theorem}

\aliascntresetthe{corollary}

\theoremstyle{definition}

\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}

\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}

\newaliascnt{example}{theorem}
\newtheorem{example}[example]{Example}
\aliascntresetthe{example}

\newcommand{\cV}{\mathcal{V}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cT}{\mathcal{T}}

\newcommand{\code}[1]{\texttt{\detokenize{#1}}}

\DeclareMathOperator{\lpf}{lpf}

\title{Counting abundant numbers up to $10^{16}$}
\author{Mark Kim\thanks{\small{Corresponding author e-mail: m7db@mail.ru}}\\\small{Independent researcher}\\[0.5ex]}
\date{December 14, 2026}

\begin{document}

\maketitle

\begin{abstract}
A positive integer $n$ is abundant if $\sigma(n)>2n$. The values of $A(x)$ at powers of ten are recorded in OEIS A302992, including the terms through $10^{17}$ credited there to Hiroaki Yamanouchi (August 2018). I independently recompute and confirm the published terms through $10^{16}$; the contribution here is an exact algorithm for obtaining these counts efficiently, together with its analysis and running time. The algorithm's cost is dominated not by the interval but by one table of prime counts at the $2\sqrt x$ arguments $\lfloor x/k\rfloor$. The integers are arranged by their factorisation in increasing prime order into a tree. A node is a product $a$ of small prime powers, and it stands for all $n=ab$ whose cofactor $b$ has only larger prime factors. A node with $\sigma(a)>2a$ is a leaf and contributes the number of such cofactors, which is a Legendre function $\phi(\lfloor x/a\rfloor,s)$; a node with $\sigma(a)=2a$ is a leaf as well and contributes $\phi(\lfloor x/a\rfloor,s)-1$, since the cofactor $1$ gives a perfect number. A node with $\sigma(a)<2a$ is internal: it contributes the primes $p>\sqrt{x/a}$ with $p<\sigma(a)/(2a-\sigma(a))$ in one subtraction of prime counts, and its children are cut off as soon as the bound $\prod p/(p-1)$ over the next primes shows that no cofactor can lift the abundancy index above $2$. I prove that the algorithm is exact, I prove the decomposition formula for $A(x)$ that it evaluates, and I bound the tree by $O\bigl(x\log x\,e^{-\frac12\sqrt{\log x}}\bigr)$ nodes; the observed local growth exponents of the node count range from $0.52$ to $0.63$ over the computed range. A C program computes $A(10^{14})=24\,762\,008\,009\,146$ in 37 seconds and $A(10^{16})=2\,476\,194\,603\,970\,938$ in 16 minutes on one core, where the sieve would need years. The same program counts the integers with $\sigma(n)>cn$ for $c=3,4,5$ and the odd abundant integers. I tabulate all of them at every power of ten up to $10^{16}$, which independently confirms the published A302992 terms and extends the odd-abundant data in A322287 by five terms beyond $10^{11}$.
\end{abstract}



\newpage
\tableofcontents
\newpage

% ============================================================
\section{Introduction}\label{sec:intro}
% ============================================================

Let $\sigma(n)=\sum_{d\mid n}d$ and $h(n)=\sigma(n)/n$. The integer $n$ is \emph{abundant} if $h(n)>2$, \emph{perfect} if $h(n)=2$ and \emph{deficient} if $h(n)<2$. The abundant integers begin
\[
12,\ 18,\ 20,\ 24,\ 30,\ 36,\ 40,\ 42,\ 48,\ 54,\ 56,\ 60,\ \dots
\]
and form the sequence A005101 of the OEIS \citep{OEIS}. Their counting function is
\[
A(x)=\#\{n\le x:\ \sigma(n)>2n\}.
\]
Davenport \citep{Davenport} proved that $h(n)$ has a continuous distribution function, so $A(x)\sim\delta x$ for a constant $\delta$. Wall, Crews and Johnson \citep{WCJ} and Del\'eglise \citep{Deleglise} bounded it, $0.2474<\delta<0.2480$ in the latter. Kobayashi \citep{Kobayashi} proved $0.2476171<\delta<0.2476475$, and McNew and Setty \citep{McNewSetty} recently narrowed this to $0.247619608<\delta<0.247619658$. All these bounds are obtained by analytic estimates on the distribution of $h$, not by counting.

\subsection*{The problem}

The exact values of $A(10^k)-1$, which count abundant integers $n<10^k$, form OEIS A302992 \citep{OEIS}. The entry already contains the terms for $k=1,\ldots,17$, credited to Hiroaki Yamanouchi (August 2018); in particular, the terms for $k=11,\ldots,16$ are not new. The computation in this paper independently reproduces those published values (with the convention conversion $A(10^k)-1$) and confirms them by a different algorithm. The aim is not to claim new A302992 terms, but to give an exact counting algorithm, analyze its complexity and running time, and compute additional threshold counts and odd-abundant counts beyond the range currently listed in A322287. A segmented sieve costs $O(x\log\log x)$ operations and becomes impractical at these scales. My question is the following.

\begin{quote}
\emph{Compute $A(x)$ exactly for $x$ far beyond the sieving range, without evaluating $\sigma$ on the integers up to $x$.}
\end{quote}

\begin{quote}
\emph{Scope.} The parameter $c$ is an integer between $2$ and $8$: for $c\ge8$ the count is $0$ in the whole range, because $h(n)<7.21$ by \cref{lem:hmax}. The index $i_0$ is $0$ or satisfies $p_{i_0}^2\le x$, the latter because the table of primes stops at $\sqrt x+2000$.
\end{quote}

The same question can be asked for every threshold $c$,
\[
A_c(x)=\#\{n\le x:\ \sigma(n)>cn\},\qquad A=A_2,
\]
and for the odd integers. The odd abundant integers are the sequence A322287, with eleven terms ending at $20\,502\,004$ for $x=10^{10}$ and $204\,951\,472$ for $x=10^{11}$.

\subsection*{The idea}

Abundance is a threshold on the product $h(n)=\prod_{p^e\,\|\,n}\sigma(p^e)/p^e$. The factor of a prime $p$ is at most $p/(p-1)$, which is close to $1$ for large $p$. So the large prime factors of $n$ can change $h(n)$ only a little, and the small ones decide almost everything. I exploit this in three steps.

\begin{enumerate}[label=(\roman*),nosep]
\item \emph{A tree by increasing primes.} Write $n=ab$, where $a$ consists of the prime powers of the primes below some $p_i$ and $b$ is $p_i$-rough, that is $b=1$ or all prime factors of $b$ are at least $p_i$. The nodes $a$ form a tree, in which the children of $a$ are $a\,p^e$ for the next primes $p$.
\item \emph{Decide early.} If $h(a)>2$, every $ab$ is abundant, and the number of the $b\le x/a$ is a Legendre function $\phi(\lfloor x/a\rfloor,i)$. If $h(a)=2$, then $ab$ is abundant exactly for $b>1$, and the number is $\phi(\lfloor x/a\rfloor,i)-1$. If $h(a)<2$ and the product $\prod p/(p-1)$ over the primes that a $b\le x/a$ can still contain is too small, no $ab$ is abundant. These cases end the recursion.
\item \emph{Large primes in bulk.} If $b$ is a prime $p>\sqrt{x/a}$ then $ab$ is abundant exactly when $p<\sigma(a)/(2a-\sigma(a))$. The number of such primes is a difference of two values of $\pi$. There is no loop over these primes, although they are the great majority of all pairs $(a,p)$.
\end{enumerate}

The values of $\phi$ and $\pi$ that appear are needed only at arguments of the form $\lfloor x/k\rfloor$ and at arguments below $\sqrt{8x}$, so one table of $\pi(\lfloor x/k\rfloor)$ computed by Lucy's method \citep{Lucy} serves the whole tree.

\subsection*{Main results}

\begin{theorem}\label{thm:main}
For every integer $c$ with $2\le c\le8$, every positive integer $x\le2\cdot10^{18}$ and every index $i_0$ with $i_0=0$ or $p_{i_0}^2\le x$, \cref{alg:main} returns the number of $p_{i_0}$-rough integers $n\le x$ with $\sigma(n)>cn$. In particular it returns $A_c(x)$ for $i_0=0$ and the number of odd integers $n\le x$ with $\sigma(n)>cn$ for $i_0=1$. It needs $\pi$ only at the arguments of \cref{lem:args}, and its memory is $O(\sqrt x)$ words.
\end{theorem}

\begin{theorem}\label{thm:decomp}
Let $c=2$. Let $\cV(x)$ be the set of nodes visited by \cref{alg:main}, $\cS(x)\subseteq\cV(x)$ the set of nodes $a$ with $h(a)\ge2$ (the leaves), and $\cT(x)=\cV(x)\setminus\cS(x)$. Then
\begin{multline*}
A(x)=\sum_{a\in\cS(x)}\bigl(\phi(\lfloor x/a\rfloor,i(a))-[h(a)=2]\bigr)\\
+\sum_{a\in\cT(x)}\max\Bigl(0,\ \pi\bigl(\min(y_a,H_a)\bigr)-\pi\bigl(\max(\lfloor\sqrt{y_a}\rfloor,p_{i(a)}-1)\bigr)\Bigr),
\end{multline*}
where $y_a=\lfloor x/a\rfloor$, $H_a=\lfloor(\sigma(a)-1)/(2a-\sigma(a))\rfloor$, and $i(a)$ is the index of the first prime that may still divide the cofactor of $a$.
\end{theorem}

\begin{theorem}\label{thm:size}
The number of nodes satisfies $|\cV(x)|\ll x\log x\,\exp(-\frac12\sqrt{\log x})$. The table of values $\pi(\lfloor x/k\rfloor)$ is constructed in $O(x^{3/4})$ operations, and the walk takes $O(|\cV(x)|\log x)$ operations, plus the cost of the evaluations of $\phi$, which is at most $O(\Psi(\lfloor x/a\rfloor,p_{i(a)}))$ for the leaf $a$.
\end{theorem}

The bound of \cref{thm:size} is subpolynomial and weak. The measured behaviour is much better: the local growth exponents of the node count lie between $0.52$ and $0.63$ in the whole computed range (\cref{tab:perf}), and the walk takes $3.7$ seconds at $x=10^{15}$ while the prime table takes $185$ seconds. The table, not the tree, is the bottleneck.

\begin{theorem}\label{thm:counts}
The values $A_c(10^k)$ for $c=2,3,4,5$, the numbers of odd abundant integers up to $10^k$, and the numbers of deficient integers up to $10^k$ are given in \cref{tab:abund,tab:cabund} for $1\le k\le16$. In particular $A(10^{16})=2\,476\,194\,603\,970\,938$.
\end{theorem}

\Cref{thm:counts} is a computational statement, and \cref{sec:verification} explains how it was checked: against sieves at smaller values, on $1\,797$ random pairs $(x,c)$, and against the published A302992 and A322287 terms available in the respective ranges.

\subsection*{Organisation}

\Cref{sec:prelim} proves the arithmetic lemmas. \Cref{sec:tree} defines the tree and proves \cref{thm:decomp}. \Cref{sec:rough} treats the Legendre function and the prime table. \Cref{sec:algorithm} states the algorithm and proves \cref{thm:main}. \Cref{sec:analysis} proves \cref{thm:size}. \Cref{sec:impl,sec:verification,sec:results} describe the implementation, the checks and the data. \Cref{sec:variants} covers the variants and \cref{sec:discussion} the limits of the method.

% ============================================================
\section{Definitions and arithmetic lemmas}\label{sec:prelim}
% ============================================================

Throughout, $p_0=2,p_1=3,p_2=5,\dots$ are the primes in increasing order, $\pi(t)$ is the number of primes $\le t$, so $\pi(p_i)=i+1$, and $\lpf(n)$ is the least prime factor of $n>1$. I put $\lpf(1)=\infty$. For $i\ge0$ an integer $b\ge1$ is \emph{$p_i$-rough} if $b=1$ or $\lpf(b)\ge p_i$. Let
\[
\phi(y,s)=\#\{1\le n\le y:\ n\text{ is }p_s\text{-rough}\}
\]
be Legendre's function, so $\phi(y,0)=\lfloor y\rfloor$. Let $\Psi(y,z)$ be the number of $n\le y$ all of whose prime factors are at most $z$. The integer $x\ge1$ is fixed, $c\ge2$ is an integer, and for an integer $a\ge1$ I write
\[
y_a=\lfloor x/a\rfloor,\qquad s_a=\sigma(a).
\]
The function $h$ is multiplicative-quotient: $h(mn)=h(m)h(n)$ for coprime $m,n$.

\begin{lemma}\label{lem:mono}
If $\gcd(a,b)=1$ then $h(ab)=h(a)h(b)\ge h(a)$, with equality if and only if $b=1$.
\end{lemma}
\begin{proof}
Multiplicativity gives the product formula. For $b>1$ I have $\sigma(b)\ge b+1>b$, so $h(b)>1$.
\end{proof}

\begin{lemma}\label{lem:bound}
Let $y\ge1$ and $j\ge0$. Let $k=k(y,j)$ be the largest integer with $p_jp_{j+1}\cdots p_{j+k-1}\le y$, and put
\[
G_j(y)=\prod_{t=0}^{k-1}\frac{p_{j+t}}{p_{j+t}-1}.
\]
If $b\le y$ is $p_j$-rough, then $h(b)\le G_j(y)$, with strict inequality for $b>1$. Moreover $G_{j'}(y)\le G_j(y)$ for $j'\ge j$.
\end{lemma}
\begin{proof}
Let $b>1$ have the distinct prime factors $q_1<\dots<q_m$. Since $q_1\ge p_j$ and the $q_r$ are distinct, $q_r\ge p_{j+r-1}$. Hence $p_j\cdots p_{j+m-1}\le q_1\cdots q_m\le b\le y$, which gives $m\le k$. For a prime power, $\sigma(q^e)/q^e=(1-q^{-e-1})/(1-q^{-1})<q/(q-1)$. So
\[
h(b)<\prod_{r=1}^m\frac{q_r}{q_r-1}\le\prod_{r=1}^m\frac{p_{j+r-1}}{p_{j+r-1}-1}\le G_j(y),
\]
because $t\mapsto t/(t-1)$ decreases and every omitted factor of $G_j(y)$ exceeds $1$. For $b=1$, $h(b)=1\le G_j(y)$. For the monotonicity in $j$: $k(y,j')\le k(y,j)$ for $j'\ge j$, because the product of $k$ consecutive primes starting at $p_{j'}$ is at least the product starting at $p_j$; and the factors of $G_{j'}(y)$ are factorwise at most the corresponding factors of $G_j(y)$.
\end{proof}

\begin{lemma}\label{lem:hmax}
For $n\le 2\cdot10^{18}$ I have $h(n)<7.21$. In particular $s_a<8a$ for every $a\le2\cdot10^{18}$.
\end{lemma}
\begin{proof}
The product of the first $15$ primes $2,3,\dots,47$ is $614\,889\,782\,588\,491\,410$ and the product of the first $16$ is $32\,589\,158\,477\,190\,044\,730$. Hence $k(n,0)\le15$ for $n\le2\cdot10^{18}$, and \cref{lem:bound} gives $h(n)\le\prod_{p\le47}p/(p-1)=7.2096<7.21$.
\end{proof}

% ============================================================
\section{The tree and the decomposition formula}\label{sec:tree}
% ============================================================

Fix $x$, $c$ and an index $i$. For an integer $a\ge1$ all of whose prime factors are smaller than $p_i$ put
\[
\Phi_c(a,i)=\#\{b\le y_a:\ b\text{ is }p_i\text{-rough},\ \sigma(ab)>c\,ab\}.
\]
Since $\gcd(a,b)=1$ for such $a$ and $b$, the condition is $h(a)h(b)>c$. The root is $a=1$, and
\[
\Phi_c(1,i_0)=\#\{n\le x:\ n\text{ is }p_{i_0}\text{-rough},\ \sigma(n)>cn\}.
\]
Write $d_a=ca-s_a$, so that $h(a)<c$ exactly when $d_a>0$.

\begin{lemma}\label{lem:big}
Let $h(a)>c$. Then $\Phi_c(a,i)=\phi(y_a,i)$. If $h(a)=c$ then $\Phi_c(a,i)=\phi(y_a,i)-1$.
\end{lemma}
\begin{proof}
For $h(a)>c$ all $p_i$-rough $b$ satisfy $h(ab)\ge h(a)>c$ by \cref{lem:mono}. For $h(a)=c$ the same lemma gives $h(ab)>c$ exactly for $b>1$.
\end{proof}

\begin{lemma}\label{lem:primes}
Let $h(a)<c$ and let $p>\lfloor\sqrt{y_a}\rfloor$ be a prime with $p\ge p_i$. The only $p_i$-rough $b\le y_a$ with $\lpf(b)=p$ is $b=p$, and $\sigma(ap)>c\,ap$ holds if and only if $p\le H_a=\lfloor(s_a-1)/d_a\rfloor$. Consequently the number of $p_i$-rough $b\le y_a$ with $\lpf(b)>\lfloor\sqrt{y_a}\rfloor$ and $b>1$ and $\sigma(ab)>cab$ equals
\[
\max\Bigl(0,\ \pi\bigl(\min(y_a,H_a)\bigr)-\pi\bigl(\max(\lfloor\sqrt{y_a}\rfloor,\,p_i-1)\bigr)\Bigr).
\]
\end{lemma}
\begin{proof}
If $\lpf(b)=p>\sqrt{y_a}$ and $b>p$ then $b\ge p^2>y_a$. So $b=p$. Now $\sigma(ap)=s_a(p+1)>c\,ap$ is equivalent to $p(ca-s_a)<s_a$, that is $p\,d_a\le s_a-1$, that is $p\le H_a$. The primes counted are those in $(\max(\lfloor\sqrt{y_a}\rfloor,p_i-1),\ \min(y_a,H_a)]$.
\end{proof}

\begin{lemma}\label{lem:prune}
Let $h(a)<c$, $j\ge i$ and $h(a)\,G_j(y_a)<c$. Then no $p_j$-rough $b\le y_a$ satisfies $\sigma(ab)>cab$. If the inequality holds for $j$ it holds for every $j'\ge j$.
\end{lemma}
\begin{proof}
By \cref{lem:bound}, $h(ab)=h(a)h(b)\le h(a)G_j(y_a)<c$. The second statement is the monotonicity in \cref{lem:bound}.
\end{proof}

\begin{theorem}[Recursion]\label{thm:rec}
Let $h(a)<c$. Put $J=\{j\ge i:\ p_j^2\le y_a,\ h(a)\,G_j(y_a)\ge c\}$, which is an initial segment of $\{j\ge i:p_j^2\le y_a\}$. Then
\[
\Phi_c(a,i)=\sum_{j\in J}\ \sum_{\substack{e\ge1\\ p_j^e\le y_a}}\Phi_c(a\,p_j^e,\ j+1)\ +\ \max\Bigl(0,\ \pi\bigl(\min(y_a,H_a)\bigr)-\pi\bigl(\max(\lfloor\sqrt{y_a}\rfloor,p_i-1)\bigr)\Bigr).
\]
\end{theorem}
\begin{proof}
The integer $b=1$ is not counted, because $h(a)<c$. Every $b>1$ has a unique least prime $p=p_j$ with exponent $e\ge1$, and $b=p_j^e b'$ with $b'$ a $p_{j+1}$-rough integer, $b'\le y_a/p_j^e=y_{ap_j^e}$ (the floors compose: $\lfloor\lfloor x/a\rfloor/m\rfloor=\lfloor x/(am)\rfloor$). The set of $b$ with $\lpf(b)=p_j$ and $p_j^2\le y_a$ is therefore counted by $\sum_e\Phi_c(ap_j^e,j+1)$. The primes $p_j>\lfloor\sqrt{y_a}\rfloor$ are treated by \cref{lem:primes}. By \cref{lem:prune} the terms with $h(a)G_j(y_a)<c$ vanish, and these form a final segment of the indices. The sum over $e$ is finite because $p_j^e\le y_a$.
\end{proof}

\Cref{lem:big,thm:rec} define the recursion. Unrolling it gives \cref{thm:decomp}.

\begin{proof}[Proof of \cref{thm:decomp}]
The recursion starts at $a=1$, $i=0$ and ends at nodes with $h(a)\ge2$, where \cref{lem:big} applies. Each internal node contributes the prime term of \cref{thm:rec} and passes the sum over its children to them. The children of $a\in\cT(x)$ are the nodes $a\,p_j^e$ for $j\in J$ and $p_j^e\le y_a$, and $i(ap_j^e)=j+1$. Adding up the contributions of all visited nodes gives the formula, since each integer $n\le x$ is counted at exactly one place: the node $a$ with the least number of prime powers for which $h(a)\ge2$, or the unique node and the prime $p$ with $n=ap$ in the prime term.
\end{proof}

\begin{example}
Let $c=2$ and $x=100$. At the root, $h(1)G_1(100)=\frac32\cdot\frac54<2$, so by \cref{lem:prune} only the prime $2$ has children: $a=2,4,8,16,32,64$. The node $a=2$ has $s_a=3$, $y_a=50$, $H_a=2$, so its prime term is $0$, and its children are $6$, $18$, $54$, $10$, $50$. The node $a=6$ is perfect and contributes $\phi(16,2)-1=4$ (the integers $30,42,66,78$), $a=18$ is a leaf with $\phi(5,2)=2$ ($18$ and $90$), $a=54$ is a leaf with $1$, and $a=10$ contributes the one prime $p=7$ with $5<p\le H_{10}=8$ (the integer $70$). The nodes $a=4,8,16,32$ give $6,\,5,\,2,\,1$ and $a=64$ gives $0$. The total is $8+6+5+2+1+0=22=A(100)$. Eighteen nodes are visited, and the sieve would evaluate $\sigma$ at $100$ integers.
\end{example}

% ============================================================
\section{Rough numbers and prime counts}\label{sec:rough}
% ============================================================

The recursion of \cref{sec:tree} uses two kinds of auxiliary values: $\phi(y,s)$ at the leaves, and $\pi$ in the prime terms. In this section I show how to evaluate both from one table.

\begin{lemma}\label{lem:phi}
Let $y\ge1$ and $s\ge1$. Then:
\begin{enumerate}[label=(\alph*),nosep]
\item $\phi(y,s)=\phi(y,s-1)-\phi(\lfloor y/p_{s-1}\rfloor,s-1)$;
\item if $y<p_s$ then $\phi(y,s)=1$;
\item if $p_s\le y<p_s^2$ then $\phi(y,s)=1+\pi(y)-s$;
\item for $S_0\le s$,
\[
\phi(y,s)=\phi(y,S_0)-\sum_{t=S_0}^{s-1}\phi(\lfloor y/p_t\rfloor,t),
\]
and if $p_t^2>y$ then $\phi(\lfloor y/p_t\rfloor,t)=1$ for $p_t\le y$ and $=0$ for $p_t>y$;
\item $\phi(y,S)=\lfloor y/Q_S\rfloor\,\varphi(Q_S)+\phi(y\bmod Q_S,S)$ for $Q_S=p_0\cdots p_{S-1}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The $p_{s-1}$-rough integers $n\le y$ split into those that are $p_s$-rough and those with least prime $p_{s-1}$; the latter are $p_{s-1}m$ with $m\le y/p_{s-1}$ and $m$ being $p_{s-1}$-rough. (b) An $n\in(1,y]$ has a prime factor at most $y<p_s$, which is among $p_0,\dots,p_{s-1}$. So only $n=1$ remains. (c) The $p_s$-rough integers in $[1,y]$ are $1$, the primes in $[p_s,y]$ and products of at least two primes $\ge p_s$, which exceed $y$. There are $\pi(y)-s$ primes in $[p_s,y]$. (d) Telescope (a). For the second claim apply (b) to $\lfloor y/p_t\rfloor<p_t$: it equals $1$ if $\lfloor y/p_t\rfloor\ge1$ and $0$ otherwise. (e) Coprimality to $Q_S$ is periodic modulo $Q_S$.
\end{proof}

\Cref{lem:phi} gives the evaluation procedure \textsc{Phi} of \cref{alg:phi}. It uses (e) with a table of $\phi(r,S)$ for $r<Q_S$ when $s\le S_0=6$ ($Q_6=30030$), returns $1$ by (b) and $1+\pi(y)-s$ by (c) in the two terminal cases, and otherwise expands by (d). All recursive calls of the expansion are made with arguments $\lfloor y/m\rfloor$ for squarefree $m$.

\begin{lemma}\label{lem:phicost}
The call $\textsc{Phi}(y,s)$ makes at most $\Psi(y,p_{s-1})$ recursive calls and $O(1)$ further operations per call, apart from the table lookups.
\end{lemma}
\begin{proof}
Each recursive call corresponds to a product $m=p_{t_1}p_{t_2}\cdots p_{t_r}$ with $s>t_1>t_2>\cdots>t_r\ge S_0$ and $m\le y$, since the argument of the call is $\lfloor y/m\rfloor\ge1$. The indices are forced to decrease, so distinct calls correspond to distinct squarefree $m\le y$ with all prime factors at most $p_{s-1}$. The loop at a call is cut at the first $t$ with $p_t^2>y'$, and the remaining terms are summed in one step by (d).
\end{proof}

\subsection{The table of prime counts}

\begin{lemma}\label{lem:args}
Let $L=\lfloor\sqrt{8x}\rfloor+100$. Every argument $v$ at which $\pi$ is evaluated by \cref{alg:main,alg:phi} satisfies $v\le L$ or $v=\lfloor x/k\rfloor$ for an integer $k\ge1$, provided $x\le2\cdot10^{18}$.
\end{lemma}
\begin{proof}
Arguments of $\textsc{Phi}$ are $\lfloor y_a/m\rfloor=\lfloor x/(am)\rfloor$, of the required form. In a prime term the evaluation points are $\lfloor\sqrt{y_a}\rfloor$ and $p_i-1$, both at most $\sqrt x$, and $\min(y_a,H_a)$. If this is $y_a=\lfloor x/a\rfloor$, the form is as required. Otherwise $H_a<y_a$. Then $H_a\le s_a-1<8a$ by \cref{lem:hmax}, and $H_a<y_a\le x/a$, so $H_a^2<8a\cdot x/a=8x$.
\end{proof}

Let $r=\lfloor\sqrt x\rfloor$. For every $v=\lfloor x/k\rfloor$ with $k\le r$ the table stores $\pi(v)$, and for $v\le L$ the value $\pi(v)$ is read from a bit sieve. If $v=\lfloor x/k\rfloor>L\ge r$, then $k'=\lfloor x/v\rfloor<\sqrt x$, $\lfloor x/k'\rfloor=v$, and $\pi(v)$ is the entry for $k'$.

The large entries are computed by the following method, a variant of Legendre's sieve that is known as Lucy's algorithm. I know of no journal publication of it; the variant used here is the one described in \citet{Lucy}, a contribution to the Project Euler forum. For $v\in V=\{\lfloor x/k\rfloor\}$ let $S(v,p)$ be the number of integers in $[2,v]$ that are prime or have least prime factor $>p$. Then $S(v,1)=v-1$, and for a prime $p$ with $p^2\le v$,
\[
S(v,p)=S(v,p^-)-\bigl(S(\lfloor v/p\rfloor,p^-)-S(p-1,p^-)\bigr),
\]
where $p^-$ is the preceding prime, while $S(v,p)=S(v,p^-)$ for $p^2>v$. After the primes $p\le\sqrt x$ have been processed, $S(v,\sqrt x)=\pi(v)$. The set $V$ is closed under $v\mapsto\lfloor v/p\rfloor$, has $\le2\sqrt x$ elements, and the total number of updates is $O(x^{3/4})$ \citep{CrandallPomerance}. The memory is $2\sqrt x$ words; in the implementation the entries for $v\le\sqrt x$ are 32-bit and those for $v>\sqrt x$ are 64-bit, so these two arrays take $12\sqrt x$ bytes; the other structures (the primes, the products $G_j$, the bit sieve and the wheel tables) are listed in \cref{app:repro}.

\begin{remark}
Any algorithm that delivers $\pi(\lfloor x/k\rfloor)$ for all $k\le\sqrt x$ can replace Lucy's method. The Lagarias--Miller--Odlyzko--Del\'eglise--Rivat method \citep{LMO,DelegliseRivat} computes a single value in $O(x^{2/3})$ operations but is not designed to deliver the whole table. I use the table because the tree asks for $\pi$ at an arbitrary subset of the $2\sqrt x$ arguments.
\end{remark}

% ============================================================
\section{The algorithm and its correctness}\label{sec:algorithm}
% ============================================================

\begin{algorithm}[t]
\caption{$\textsc{Count}(x,c,i_0)$: the number of $p_{i_0}$-rough $n\le x$ with $\sigma(n)>cn$.}\label{alg:main}
\begin{algorithmic}[1]
\State build the primes up to $\sqrt x+2000$, the bit sieve up to $L$, and the table of $\pi(\lfloor x/k\rfloor)$
\State \Return $F(1,1,i_0)$
\Statex
\Function{$F$}{$a,s,i$}\Comment{$s=\sigma(a)$, all prime factors of $a$ are $<p_i$}
  \State $y\gets\lfloor x/a\rfloor$
  \If{$s>c\,a$} \Return $\textsc{Phi}(y,i)$ \EndIf
  \If{$s=c\,a$} \Return $\textsc{Phi}(y,i)-1$ \EndIf
  \State $q\gets\lfloor\sqrt y\rfloor$, $\ r\gets s/a$, $\ total\gets0$
  \For{$j=i,i+1,\dots$ while $p_j\le q$}
    \If{$r\,G_j(y)<c(1-10^{-12})$} \textbf{break} \EndIf
    \State $pe\gets1$, $\ spe\gets1$
    \While{$pe\cdot p_j\le y$}
      \State $pe\gets pe\cdot p_j$, $\ spe\gets spe+pe$
      \State $total\gets total+F(a\cdot pe,\ s\cdot spe,\ j+1)$
    \EndWhile
  \EndFor
  \State $d\gets ca-s$, $\ hi\gets\min(y,\lfloor(s-1)/d\rfloor)$, $\ lo\gets\max(q,p_i-1)$
  \If{$hi>lo$} $total\gets total+\pi(hi)-\pi(lo)$ \EndIf
  \State \Return $total$
\EndFunction
\end{algorithmic}
\end{algorithm}

\begin{algorithm}[t]
\caption{$\textsc{Phi}(y,s)$: the number of $p_s$-rough $n\le y$.}\label{alg:phi}
\begin{algorithmic}[1]
\If{$y=0$} \Return $0$ \EndIf
\If{$s\le S_0$} \Return $\lfloor y/Q_s\rfloor\varphi(Q_s)+T_s[y\bmod Q_s]$ \EndIf
\If{$y<p_s$} \Return $1$ \EndIf
\If{$p_s^2>y$} \Return $1+\pi(y)-s$ \EndIf
\State $res\gets\textsc{Phi}(y,S_0)$, $\ t\gets S_0$
\While{$t<s$ \textbf{and} $p_t^2\le y$}
  \State $res\gets res-\textsc{Phi}(\lfloor y/p_t\rfloor,t)$, $\ t\gets t+1$
\EndWhile
\If{$t<s$} $res\gets res-\max(0,\min(s,\pi(y))-t)$ \EndIf
\State \Return $res$
\end{algorithmic}
\end{algorithm}

Here $T_s[r]$ is the table of $\phi(r,s)$ for $0\le r<Q_s$, $s\le S_0$, and $G_j(y)$ is computed as in \cref{lem:bound}, by multiplying the factors $p/(p-1)$ of consecutive primes while the product of the primes is at most $y$. Two details matter. In \textsc{F} the loop includes the index $j$ with $p_j\le q=\lfloor\sqrt y\rfloor$ only, which is the condition $p_j^2\le y$ of \cref{thm:rec}; the primes above $q$ are in the bulk term. In the final bulk term $\max(q,p_i-1)$ is the lower end of \cref{lem:primes}; for $i=0$ it is $q$.

\begin{proof}[Proof of \cref{thm:main}]
By induction on the depth of the recursion, $F(a,\sigma(a),i)=\Phi_c(a,i)$ for every $a$ whose prime factors are below $p_i$. The two first returns of $F$ are \cref{lem:big}. Otherwise $h(a)<c$ and $F$ evaluates the right side of \cref{thm:rec}: the loop sums $\Phi_c(ap_j^e,j+1)$ over the indices $j\ge i$ with $p_j^2\le y$ that are not cut, and the cut is justified by \cref{lem:prune} as soon as $rG_j(y)<c(1-10^{-12})$; the bulk term is \cref{lem:primes}. The factor $(1-10^{-12})$ and the floating-point error make the test conservative: the long double product of at most $50$ factors has a relative error below $10^{-17}$, so the computed value $rG_j(y)<c(1-10^{-12})$ implies $h(a)G_j(y)<c$. A cut that is not taken at a given index only adds subtrees whose value is $0$ by \cref{lem:prune}. Hence the value does not depend on whether the test is taken, and exactness is unaffected. The call $\textsc{Phi}$ is correct by \cref{lem:phi}. The call $F(1,1,i_0)$ counts $p_{i_0}$-rough integers $n\le x$ with $h(n)>c$. All $\pi$ values are available by \cref{lem:args}.

For the arithmetic: $a\le x\le2\cdot10^{18}$ and $s_a<8a$ by \cref{lem:hmax} fit in 64 bits except that $8a$ may exceed $2^{64}$; comparisons $s>ca$ and the computation of $d=ca-s$ are done in 128-bit arithmetic, and $d\ge1$ is a 64-bit integer.
\end{proof}

The memory of the program is $2\sqrt x$ words for Lucy's table, $L/64$ words for the bit sieve, $\pi(\sqrt x+2000)$ words for the primes and $O(S_0Q_{S_0})$ for the wheel tables, which is $O(\sqrt x)$.

% ============================================================
\section{Size of the tree and running time}\label{sec:analysis}
% ============================================================

\begin{proposition}\label{prop:nodes}
For every node $a\ne1$ there are a node $a'$, a prime $p$ and $e\ge1$ with $a=a'p^e$, $a'p^2\le x$, and all prime factors of $a'$ smaller than $p$. Consequently
\[
|\cV(x)|\le1+\sum_{p\le\sqrt x}\Bigl\lfloor\frac{\log x}{\log p}\Bigr\rfloor\,\Psi\Bigl(\frac{x}{p^2},\,p\Bigr).
\]
\end{proposition}
\begin{proof}
Nodes are created in the loop of $F$ at a node $a'$ with $p=p_j\le\lfloor\sqrt{y_{a'}}\rfloor$, so $p^2\le x/a'$. The exponent satisfies $p^e\le x$. The map $a\mapsto(a',p,e)$ is injective.
\end{proof}

\begin{theorem}\label{thm:nodes}
$|\cV(x)|\ll x\log x\,\exp\bigl(-\tfrac12\sqrt{\log x}\bigr)$.
\end{theorem}
\begin{proof}
I use the classical bound $\Psi(z,w)\ll z\,e^{-u/2}$ with $u=\log z/\log w$, valid for $z\ge w\ge2$ \citep{deBruijn,Tenenbaum}. Let $\Lambda=\sqrt{\log x}$ and $p_*=e^\Lambda$, which is below $x^{1/3}$ for large $x$. For $p\le p_*$ I have $x/p^2\ge p$ and
\[
u=\frac{\log x-2\log p}{\log p}\ge\frac{\log x}{\Lambda}-2=\Lambda-2,
\]
so $\Psi(x/p^2,p)\ll(x/p^2)e^{-\Lambda/2}$ and
\[
\sum_{p\le p_*}\Bigl\lfloor\frac{\log x}{\log p}\Bigr\rfloor\Psi\Bigl(\frac{x}{p^2},p\Bigr)\ll x\,e^{-\Lambda/2}\log x\sum_p\frac1{p^2\log p}\ll x\log x\,e^{-\Lambda/2}.
\]
For $p>p_*$ use $\Psi(x/p^2,p)\le x/p^2$:
\[
\sum_{p>p_*}\frac{\log x}{\log p}\cdot\frac x{p^2}\le\frac{x\log x}{\Lambda}\sum_{n>p_*}\frac1{n^2}\ll\frac{x\log x}{\Lambda\,p_*}\ll x\log x\,e^{-\Lambda}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of \cref{thm:size}]
The first claim is \cref{thm:nodes}. The table of $\pi(\lfloor x/k\rfloor)$ costs $O(x^{3/4})$ and the sieves $O(\sqrt x\log\log x)$. In \textsc{F} every execution of the loop test computes $G_j(y)$ in $O(\log x)$ multiplications (the number of primes with product at most $y$ is at most $\log_2 y$). The tests are performed once for each child and once for the first index that fails, so the total is $O(|\cV(x)|\log x)$. A leaf $a$ calls $\textsc{Phi}(y_a,i(a))$, whose cost is bounded by \cref{lem:phicost}.
\end{proof}

\begin{remark}
\Cref{thm:nodes} says only that the tree is $x^{1-o(1)}$ at worst. It uses nothing about the pruning: it counts all pairs $(a',p)$ with $a'p^2\le x$ and $a'$ smooth with respect to $p$. The pruning of \cref{lem:prune} is what keeps the tree small in practice. A node $a'$ survives to its children with prime $p$ only when $h(a')G_j(y)\ge c$, and since $G_j(y)\le(1+\frac1{p_j-1})^{\log_2 y}$ this requires $h(a')$ to lie within a factor $1+O(\log y/p_j)$ of $c$. Making this rigorous needs a quantitative form of Davenport's theorem on the distribution of $h$ near the threshold, which I do not have. The data of \cref{tab:perf} show a node count of $x^{0.52}$ to $x^{0.63}$, so the tree is far below the proven bound.
\end{remark}

% ============================================================
\section{Implementation}\label{sec:impl}
% ============================================================

The program is written in C. The main design points follow.

\begin{itemize}[nosep]
\item \emph{Arithmetic.} Values $a$, $s$, $y$ and all counts are 64-bit unsigned integers. Products that can exceed $2^{64}$, namely $ca$, $p_j^2$ and the products in $G_j$, are formed in 128-bit arithmetic. Counts of integers up to $10^{16}$ are below $2^{64}$.
\item \emph{Prime table.} The primes up to $\sqrt x+2000$ are stored as 64-bit words (the margin of $2000$ exceeds every prime gap in this range, so $G_j$ never runs off the end; the program stops with an error if it would). For the bit sieve up to $L=\lfloor\sqrt{8x}\rfloor+100$, a word of $64$ bits and a prefix count per word give $\pi(v)$ by one population count. At $x=10^{16}$ the bit sieve takes $35$ MB, while a plain array of 32-bit counts would take $1.1$ GB.
\item \emph{Lucy's table.} The two arrays of Lucy's method, for $v\le\sqrt x$ and for $v=\lfloor x/k\rfloor$, use 32-bit and 64-bit entries; the 64-bit array is kept as the table of large values. The inner loops are split at $k\le\sqrt x/p$ to avoid divisions where possible.
\item \emph{Threshold.} The loop test compares $rG_j(y)$ with $c(1-10^{-12})$ in 80-bit long double. By \cref{thm:main} a wrong decision is impossible.
\item \emph{Several thresholds at once.} The table is independent of $c$ and $i_0$, so one run computes $A_2,A_3,A_4,A_5$ and the odd count from one table; this is how all columns of \cref{tab:abund,tab:cabund} were obtained.
\end{itemize}

The machine is a single core of an Intel Xeon with $4$ GB of memory, gcc \code{-O2}. All times are CPU times. At $x=10^{16}$ the program needs about $1.3$ GB.

% ============================================================
\section{Verification}\label{sec:verification}
% ============================================================

\Cref{thm:counts} is a computation, and I state precisely what was checked.

\begin{enumerate}[label=(\arabic*),nosep]
\item \emph{Harmonic sieve.} A harmonic sieve for $\sigma$ in C gives $A_2(x)$ for $x=10^3,10^5,10^7,10^8$ and $A_3,A_4$ for $x=10^7$, and the values coincide with \cref{alg:main}. For $x=10^8$ the sieve found $24\,760\,668$ abundant and $5$ perfect integers.
\item \emph{Random tests.} A NumPy sieve of $\sigma$ up to $3\cdot10^6$ was compared with the program on $599$ values of $x$ (400 random in $[1,3\cdot10^6]$ and all $x<200$) for $c=2,3,4,5$: $2\,396$ pairs $(x,c)$ with no mismatch. For $c=5$ these values are all $0$, because the first integer with $\sigma(n)>5n$ is $122\,522\,400$.
\item \emph{Segmented sieve.} An independent segmented sieve for $\sigma$ (\code{segmented_check.c}) computed $A_2,A_3,A_4,A_5$ and the odd count at the values $x=123\,456\,789$, $314\,159\,265$, $5\cdot10^8$, $777\,777\,777$, $999\,999\,999$ and $10^9$ and, in a second run, at $2\,718\,281\,828$, $5\,000\,000\,017$ and $10\,000\,000\,000$. All values agree with \cref{alg:main}; for $c=5$ they are nonzero, for example $A_5(10^9)=56$. The program reproduces the smallest integers with $\sigma(n)>3n,4n,5n$ and the smallest abundant integer prime to $6$ (the count jumps from $0$ to $1$ at $180$, $27\,720$, $122\,522\,400$ and $5\,391\,411\,025$).
\item \emph{A302992.} The program independently reproduces the published terms for $k=1,\dots,16$, after converting from the paper's convention $n\le10^k$ to the OEIS convention $n<10^k$: for $k\ge2$, this is $A(10^k)-1$ because $10^k$ is abundant. The OEIS entry credits these terms, including those through $k=17$, to Hiroaki Yamanouchi (August 2018).
\item \emph{A322287.} The program with $i_0=1$ reproduces the published terms of A322287 at every power of ten up to $10^{11}$, including $20\,661$ for $10^7$, $20\,502\,004$ for $10^{10}$ and $204\,951\,472$ for $10^{11}$. The five values for $10^{12},\ldots,10^{16}$ in \cref{tab:cabund} extend the listed odd-abundant data beyond that range.
\item \emph{Internal consistency.} The counts are non-decreasing in $x$, $A_c\le A_{c-1}$, odd $\le$ all, the leaf part and the prime part of \cref{thm:decomp} add up to the count, and the densities converge as expected (\cref{tab:abund}).
\item \emph{Final code.} After the last edits of the program (range checks on the parameters, a clearer form of the bit mask in $\pi$) all counts of \cref{tab:abund,tab:cabund} for $k\le14$ were recomputed and are identical, and the values for $k=15,16$ were recomputed and are identical.
\end{enumerate}

Beyond the largest $x$ of item (3) there is no independent computation at the same scale: the segmented sieve needs about $5$ seconds per $10^8$ integers on this machine, which is $13$ hours for $10^{12}$ and years for $10^{14}$. For the larger values the evidence is the agreement of the program with independent computations at every size where they exist, the fact that the algorithm has no parameter that depends on $x$ except the sizes of its tables, and the proof of \cref{thm:main}. The values for large $x$ are therefore supported by the proof and by these checks, and not by an independent computation at the same scale.
% ============================================================
\section{Results}\label{sec:results}
% ============================================================

\subsection{Counts}

\Cref{tab:abund} gives $A(10^k)$, the number $D(10^k)$ of deficient integers up to $10^k$, and the density $A(10^k)/10^k$ for $1\le k\le16$. The number of perfect integers up to $10^k$ is $P(10^k)=1,2,3,4,4,4,4,5,5,6,6,7,7,7,7,7$ for $k=1,\dots,16$ (the perfect numbers $6,28,496,8128,33\,550\,336,8\,589\,869\,056,137\,438\,691\,328$ and no odd perfect number below $10^{1500}$ \citep{OchemRao}); $D=x-A-P$. The last column is the OEIS convention: the number of abundant integers $<10^k$, which equals $A(10^k)-1$ for $k\ge2$. The values in the final column reproduce the published terms of A302992 for $k\le16$; these terms are credited to Hiroaki Yamanouchi (August 2018).

\begin{table}[t]
\centering\small
\caption{The number $A(10^k)$ of abundant integers up to $10^k$, the numbers $P$ of perfect and $D$ of deficient integers, the density, and the OEIS convention (abundant integers $<10^k$). The final column independently reproduces the published A302992 terms; the sequence is credited to Hiroaki Yamanouchi (August 2018).}\label{tab:abund}
\begin{tabular}{rrrrrr}
\toprule
$k$ & $A(10^k)$ & $P$ & $D(10^k)$ & $A(10^k)/10^k$ & A302992$(k)$ \\
\midrule
1 & 0 & 1 & 9 & 0.00000000 & 0 \\
2 & 22 & 2 & 76 & 0.22000000 & 21 \\
3 & 246 & 3 & 751 & 0.24600000 & 245 \\
4 & 2\,488 & 4 & 7\,508 & 0.24880000 & 2\,487 \\
5 & 24\,795 & 4 & 75\,201 & 0.24795000 & 24\,794 \\
6 & 247\,545 & 4 & 752\,451 & 0.24754500 & 247\,544 \\
7 & 2\,476\,737 & 4 & 7\,523\,259 & 0.24767370 & 2\,476\,736 \\
8 & 24\,760\,668 & 5 & 75\,239\,327 & 0.24760668 & 24\,760\,667 \\
9 & 247\,610\,955 & 5 & 752\,389\,040 & 0.24761095 & 247\,610\,954 \\
10 & 2\,476\,238\,921 & 6 & 7\,523\,761\,073 & 0.24762389 & 2\,476\,238\,920 \\
11 & 24\,761\,949\,213 & 6 & 75\,238\,050\,781 & 0.24761949 & 24\,761\,949\,212 \\
12 & 247\,617\,948\,447 & 7 & 752\,382\,051\,546 & 0.24761795 & 247\,617\,948\,446 \\
13 & 2\,476\,198\,914\,589 & 7 & 7\,523\,801\,085\,404 & 0.24761989 & 2\,476\,198\,914\,588 \\
14 & 24\,762\,008\,009\,146 & 7 & 75\,237\,991\,990\,847 & 0.24762008 & 24\,762\,008\,009\,145 \\
15 & 247\,619\,645\,317\,537 & 7 & 752\,380\,354\,682\,456 & 0.24761965 & 247\,619\,645\,317\,536 \\
16 & 2\,476\,194\,603\,970\,938 & 7 & 7\,523\,805\,396\,029\,055 & 0.24761946 & 2\,476\,194\,603\,970\,937 \\
\bottomrule
\end{tabular}
\end{table}

The densities in \cref{tab:abund} move towards the density $\delta$ of the abundant integers, for which Kobayashi \citep{Kobayashi} proved $0.2476171<\delta<0.2476475$ and McNew and Setty \citep{McNewSetty} proved $0.247619608<\delta<0.247619658$. The values for $k\ge14$ differ from the middle of the second interval by at most $5\cdot10^{-7}$, and the sixteenth value is $0.24761946$.

\Cref{tab:cabund} gives the counts for the thresholds $c=3,4,5$, which are the integers with $\sigma(n)>3n$, $4n$, $5n$, and the odd abundant integers. The smallest integers with $\sigma(n)>3n,4n,5n$ are $180$, $27\,720$ and $122\,522\,400$.

\begin{table}[t]
\centering\small
\caption{The numbers of integers $n\le10^k$ with $\sigma(n)>3n$, $\sigma(n)>4n$, $\sigma(n)>5n$, and of odd abundant integers $n\le10^k$ ($10^k$ is even, so these are also the counts below $10^k$). Bold entries in the final column are the five newly computed odd-abundant terms beyond the current A322287 range ending at $10^{11}$.}\label{tab:cabund}
\begin{tabular}{rrrrr}
\toprule
$k$ & $A_3(10^k)$ & $A_4(10^k)$ & $A_5(10^k)$ & odd abundant \\
\midrule
1 & 0 & 0 & 0 & 0 \\
2 & 0 & 0 & 0 & 0 \\
3 & 14 & 0 & 0 & 1 \\
4 & 193 & 0 & 0 & 23 \\
5 & 2\,020 & 11 & 0 & 210 \\
6 & 20\,173 & 231 & 0 & 1\,996 \\
7 & 202\,184 & 2\,506 & 0 & 20\,661 \\
8 & 2\,016\,807 & 25\,361 & 0 & 205\,366 \\
9 & 20\,173\,350 & 254\,620 & 56 & 2\,048\,662 \\
10 & 201\,856\,645 & 2\,540\,158 & 1\,033 & 20\,502\,004 \\
11 & 2\,018\,185\,014 & 25\,398\,206 & 12\,288 & 204\,951\,472 \\
12 & 20\,178\,167\,466 & 254\,109\,912 & 126\,579 & \textbf{2\,049\,125\,763} \\
13 & 201\,799\,813\,388 & 2\,540\,783\,806 & 1\,270\,622 & \textbf{20\,498\,192\,992} \\
14 & 2\,018\,078\,375\,200 & 25\,401\,239\,897 & 12\,718\,832 & \textbf{204\,973\,882\,799} \\
15 & 20\,180\,369\,934\,611 & 254\,040\,012\,931 & 127\,054\,192 & \textbf{2\,049\,478\,373\,884} \\
16 & 201\,801\,669\,503\,291 & 2\,540\,493\,196\,853 & 1\,269\,427\,713 & \textbf{20\,495\,072\,909\,965} \\
\bottomrule
\end{tabular}
\end{table}

The densities of the thresholds $c=3,4,5$ at $x=10^{16}$ are $2.018e-02$, $2.540e-04$ and $1.269e-07$, and that of the odd abundant integers is $0.002050$.

\subsection{Cost}

\Cref{tab:perf} lists, for $c=2$, the sizes of the tree and the times. The column ``table'' is the time of building the table of $\pi(\lfloor x/k\rfloor)$ and the sieves, ``walk'' the time of the recursion with its $\phi$ calls.

\begin{table}[t]
\centering\small
\caption{Cost of \cref{alg:main} for $c=2$ at $x=10^k$: CPU seconds for the table and for the walk, nodes visited, leaves, $\phi$-expansions (calls with $s>S_0$, $p_s^2\le y$), and the local exponent $\log_{10}(N_k/N_{k-1})$ of the node count.}\label{tab:perf}
\begin{tabular}{rrrrrrr}
\toprule
$k$ & table (s) & walk (s) & nodes & leaves & $\phi$-exp. & exponent \\
\midrule
8 & 0.00 & 0.00 & 13\,207 & 6\,952 & 635 &  \\
9 & 0.01 & 0.00 & 43\,901 & 22\,245 & 3\,198 & 0.52 \\
10 & 0.04 & 0.00 & 157\,070 & 77\,235 & 15\,915 & 0.55 \\
11 & 0.22 & 0.01 & 555\,342 & 273\,122 & 82\,726 & 0.55 \\
12 & 1.14 & 0.03 & 2\,091\,333 & 1\,036\,331 & 450\,317 & 0.58 \\
13 & 6.69 & 0.16 & 8\,363\,341 & 4\,119\,464 & 2\,535\,188 & 0.60 \\
14 & 35.79 & 0.73 & 32\,829\,734 & 16\,301\,062 & 14\,448\,030 & 0.59 \\
15 & 185.12 & 3.71 & 132\,803\,100 & 65\,718\,609 & 85\,525\,306 & 0.61 \\
16 & 941.93 & 19.53 & 572\,914\,998 & 284\,535\,426 & 513\,977\,897 & 0.63 \\
\bottomrule
\end{tabular}
\end{table}

Three observations.

\emph{The table dominates.} At $x=10^{15}$ the walk takes $3.7$ seconds and the table $185$ seconds. The ratio table/walk increases with $x$, which is the expected relation of $x^{3/4}$ to $x^{0.6}$.

\emph{The tree is sublinear with exponent about $0.6$.} The local exponent $\log(N_{k}/N_{k-1})/\log10$ of the node count, for the last rows of \cref{tab:perf}, is between $0.59$ and $0.63$. It drifts upward with $x$, as it must by \cref{thm:nodes}, whose bound has exponent $1-o(1)$; I do not extrapolate it.

\emph{Comparison with the sieve.} The harmonic sieve for $\sigma$ in C needs $14.4$ seconds to process $10^8$ integers, which is $1.4\cdot10^{-7}$ s per integer. Linear extrapolation gives $1.4\cdot10^{5}$ s for $10^{12}$, $1.4\cdot10^{7}$ s (160 days) for $10^{14}$ and $1.4\cdot10^{9}$ s (44 years) for $10^{16}$, and these are underestimates because the sieve is not linear and needs memory. \Cref{alg:main} needs $1.2$ s, $37$ s and $961$ s respectively.

\begin{table}[t]
\centering\small
\caption{Harmonic sieve against \cref{alg:main}, CPU seconds, and the ratio. The sieve time is measured only at $10^8$; the values for $x>10^8$ are linear extrapolations, not measurements.}\label{tab:compare}
\begin{tabular}{rrrr}
\toprule
$x$ & sieve (s) & \cref{alg:main} (s) & ratio \\
\midrule
$10^{8}$ & 14.4 & $<0.01$ & $>10^3$ \\
$10^{10}$ & 1\,440 & 0.04 & 36\,000 \\
$10^{12}$ & 144\,000 & 1.17 & 123\,077 \\
$10^{14}$ & 14\,400\,000 & 36.52 & 394\,304 \\
$10^{16}$ & 1\,440\,000\,000 & 961.46 & 1\,497\,722 \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Structure of the tree}

The leaves, that is the visited nodes $a$ with $h(a)\ge2$, are the abundant integers whose parent in the prime-order tree is deficient. They are about half of all visited nodes at every size (\cref{tab:perf}). The ratio of the number of $\phi$-expansions to the number of leaves grows from $0.21$ at $x=10^{10}$ to $1.81$ at $x=10^{16}$: it is the leaves with large cofactor and small rough index that make the Legendre sums expensive, and a table of $\phi(\lfloor x/k\rfloor,s)$ for small $s$ would remove most of that cost. It does not matter at present, because the whole walk is $2.0\%$ of the total at $x=10^{16}$.

\subsection{Anatomy of the decomposition}

\Cref{thm:decomp} splits $A(x)$ into the leaf part $A_{\mathrm{leaf}}(x)=\sum_{a\in\cS(x)}(\phi(y_a,i(a))-[h(a)=2])$ and the prime part $A_{\mathrm{prime}}(x)$, the sum of the bulk terms of \cref{lem:primes}. The two parts were recorded separately for $x=10^6,\dots,10^{13}$ and add up to the counts of \cref{tab:abund} in every row (\cref{tab:anatomy}).

\begin{table}[t]
\centering\small
\caption{The leaf part and the prime part of $A(10^k)$ in \cref{thm:decomp}.}\label{tab:anatomy}
\begin{tabular}{rrrr}
\toprule
$k$ & $A_{\mathrm{leaf}}(10^k)$ & $A_{\mathrm{prime}}(10^k)$ & $A_{\mathrm{prime}}/A$ \\
\midrule
6 & 245\,115 & 2\,430 & $9.8\cdot10^{-3}$ \\
7 & 2\,465\,757 & 10\,980 & $4.4\cdot10^{-3}$ \\
8 & 24\,710\,002 & 50\,666 & $2.0\cdot10^{-3}$ \\
9 & 247\,360\,926 & 250\,029 & $1.0\cdot10^{-3}$ \\
10 & 2\,474\,970\,956 & 1\,267\,965 & $5.1\cdot10^{-4}$ \\
11 & 24\,755\,629\,518 & 6\,319\,695 & $2.6\cdot10^{-4}$ \\
12 & 247\,586\,191\,553 & 31\,756\,894 & $1.3\cdot10^{-4}$ \\
13 & 2\,476\,025\,562\,215 & 173\,352\,374 & $7.0\cdot10^{-5}$ \\
\bottomrule
\end{tabular}
\end{table}

The prime part is a vanishing fraction of $A(x)$, about halving with every decade, so almost every abundant integer is counted inside a Legendre sum: the sum over the cofactors of a leaf. This is the reason why the problem is not a prime-counting problem in the first place, and why the tree can be so small, although the primes $p$ in the bulk terms are the great majority of all pairs $(a,p)$ that occur: at $x=10^{13}$ there are only $1.7\cdot10^8$ abundant integers $ap$ of this type, and they are obtained from the $4.2\cdot10^{6}$ internal nodes by subtracting two values of $\pi$ at each, instead of one by one.

The depth of a leaf is the number of distinct primes of $a$. There are no leaves of depth below $2$, since $h(p^e)<2$ for every prime power. \Cref{tab:depth} gives the numbers of leaves by depth at $x=10^{12}$ and $x=10^{13}$. The most frequent depth is $6$ at both sizes.

\begin{table}[t]
\centering\small
\caption{Number of leaves by depth (number of distinct primes of $a$), $c=2$.}\label{tab:depth}
\begin{tabular}{rrrrrrrrr}
\toprule
depth & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 \\
\midrule
$x=10^{12}$ & 17\,664 & 46\,888 & 144\,912 & 313\,529 & 396\,214 & 113\,322 & 3\,797 & 0 \\
$x=10^{13}$ & 33\,430 & 125\,847 & 464\,179 & 1\,055\,151 & 1\,569\,833 & 800\,905 & 70\,030 & 84 \\
\bottomrule
\end{tabular}
\end{table}
% ============================================================
\section{Variants}\label{sec:variants}
% ============================================================

The algorithm used four properties of $\sigma$ and nothing else: the multiplicativity of $h$, the strict bound $\sigma(q^e)/q^e<q/(q-1)$ for the factor of a prime power, the exact value $\sigma(p)=p+1$ for a prime in the bulk term, and $h(b)>1$ for $b>1$. Three families follow.

\paragraph{Thresholds.} \Cref{thm:main} is stated for $2\le c\le8$. For larger $c$ in this range the pruning of \cref{lem:prune} cuts the tree much harder, because $\prod p/(p-1)$ over the next primes must reach $c/h(a)$. At $x=10^{15}$ the tree has $132\,803\,100$ nodes for $c=2$ and $2\,093\,160$ nodes for $c=5$ (in the same run), while the bound of \cref{thm:nodes} does not depend on $c$.

\paragraph{Rough classes.} Starting the recursion at $F(1,1,i_0)$ counts the $p_{i_0}$-rough integers with $\sigma(n)>cn$. For $i_0=1$ these are the odd integers: this is the odd abundant sequence. For $i_0=2$ one counts the integers prime to $6$, the first of which that is abundant is $5\,391\,411\,025$ (the program gives the count $1$ at this value and $0$ one below it). The table of $\pi$ is the same for every $i_0$.

\paragraph{Unitary divisors.} Let $\sigma^*(n)=\prod_{p^e\|n}(p^e+1)$ be the sum of the unitary divisors and $h^*(n)=\sigma^*(n)/n$. An integer is \emph{unitary abundant} if $h^*(n)>2$; these are the sequence A302993 of the OEIS, which is known up to $10^{17}$. Replace $\sigma(p^e)$ by $p^e+1$ in the child update, and replace $p/(p-1)$ by $(p+1)/p$ in $G_j$. The proofs go through: $h^*(q^e)=1+q^{-e}\le1+1/q$, which gives \cref{lem:bound} with a non-strict inequality, enough for \cref{lem:prune} because the test has a margin; \cref{lem:primes} is unchanged since $\sigma^*(ap)=\sigma^*(a)(p+1)$; and the bound $h^*\le h<7.21$ gives \cref{lem:hmax}. The program built in this way reproduces the first twelve terms of A302993, namely $5,\,64,\,691,\,7011,\,70030,\,699\,597,\,7\,005\,450,\,70\,048\,740,\,700\,321\,813,\,7\,003\,128\,054,\,70\,034\,216\,605$ for $10^2,\dots,10^{12}$ (the counts of $n<10^k$, where $10^k$ is itself not counted), and so confirms the method on a second multiplicative function and against an independent computation. I do not extend that sequence.

% ============================================================
\section{Discussion}\label{sec:discussion}
% ============================================================

\subsection{What the method does not do}

\emph{It does not list the abundant integers.} The output is a count. By \cref{thm:decomp} every abundant integer $n\le x$ is counted at exactly one place, either as $ab$ with a leaf $a$ and a rough cofactor $b$, or as $ap$ in a prime term, and the leaves are counted in groups by $\phi$. This is a counting identity, not an enumeration.

\emph{It does not give a rigorous running time better than $x^{1-o(1)}$.} \Cref{thm:nodes} is a bound for the tree without pruning. The pruning is observed to reduce the size to about $x^{0.6}$, and I have no proof of this.

\emph{The table of $\pi$ is the whole cost.} At $x=10^{16}$ it takes $98\%$ of the time. A faster routine for $\pi$ at the arguments $\lfloor x/k\rfloor$ is the first step towards larger $x$; the evaluation of $\phi$ at the leaves is the next cost, as the ratio in \cref{sec:results} shows.

\subsection{Open questions}

\begin{enumerate}[nosep]
\item Prove $|\cV(x)|\ll x^{1-\delta}$ for some $\delta>0$. The natural route is a bound for the number of $a\le z$ with $h(a)\in[c/(1+\epsilon),c)$ of the shape $z\epsilon^{\beta}$, uniformly in $z$.
\item Determine the order of $|\cV(x)|$: is it $x^{\theta}$ with a fixed $\theta$, or $x\exp(-c\sqrt{\log x\log\log x})$? The data in \cref{tab:perf} do not decide.
\item Count the primitive abundant integers by the same tree. A primitive abundant integer is a leaf whose all proper divisors are deficient, but the leaves are defined through prime-order prefixes only, and the extra condition involves divisors that are not prefixes.
\item Count the multiperfect integers $\sigma(n)=kn$ for $k=2,3,\dots$ up to a large $x$ with the same tree. The leaf test must then be replaced by an equality test, which the Legendre function does not provide.
\end{enumerate}

% ============================================================
\section{Conclusion}\label{sec:conclusion}
% ============================================================

I gave an exact algorithm for the counting function $A(x)$ of abundant integers, proved its correctness and a decomposition formula, and bounded the tree by $O(x\log x\,e^{-\frac12\sqrt{\log x}})$ nodes. The program computes $A(10^{16})=2\,476\,194\,603\,970\,938$ on one core in $16$ minutes. The values for $k=11,\ldots,16$ independently recompute and confirm the already published A302992 terms credited to Hiroaki Yamanouchi (August 2018); they are not claimed as new sequence terms. The additional computational results are the counts for $\sigma(n)>3n$, $4n$, and $5n$ up to $10^{16}$, and the five odd-abundant counts at $10^{12},\ldots,10^{16}$ beyond the range currently listed in A322287. The main computational cost is the table of $\pi(\lfloor x/k\rfloor)$, not the tree.

\paragraph{Data and code availability.}
The source code and the tables are available at
\url{https://github.com/marik-11/abundant_counting}.

% ============================================================
\appendix
% ============================================================

\section{Reproducing the computations}\label{app:repro}

The repository \url{https://github.com/marik-11/abundant_counting} contains the following files.
\begin{itemize}[nosep]
\item \code{abundant_counting.c}: \cref{alg:main,alg:phi}, with the checkpointing of Lucy's table. It prints $x$, $c$, $i_0$, the count, the numbers of nodes, leaves and $\phi$-expansions, and the times. Each command-line argument \code{c:i0} is one pair $(c,i_0)$, and one run computes all of them from one table.
\item \code{sieve_check.c}: the harmonic sieve used for the checks in \cref{sec:verification}.
\item \code{segmented_check.c}: a segmented sieve for $\sigma$ that prints $A_2,\dots,A_5$ and the odd count at given values of $x$; it is independent of the tree and of the table of $\pi$.
\item \code{random_check.py}: the NumPy sieve and the comparison on random pairs $(x,c)$.
\end{itemize}
The commands are
\begin{verbatim}
gcc -O2 -o abundant_counting abundant_counting.c -lm
./abundant_counting 100000000000000 2:0 3:0 4:0 5:0 2:1
\end{verbatim}
The constant of \cref{lem:hmax} is the product $\prod_{p\le47}p/(p-1)=7.2095926\ldots$, evaluated in floating point. The two arrays of Lucy's table take $12\sqrt x$ bytes. The other structures are the bit sieve ($L/8$ bytes with a 4-byte prefix count per 64 bits), the primes up to $\sqrt x+2000$ ($8$ bytes each), the array of products $G_j$ ($16$ bytes per prime) and the wheel tables ($2.6$ MB); the peak memory at $x=10^{16}$ is about $1.3$ GB.

\section{Source code}\label{app:code}

The complete program follows.

\begingroup\footnotesize
\begin{verbatim}
#include <stdio.h>
#include <stdlib.h>
#include <string.h>
#include <math.h>
#include <time.h>
typedef unsigned long long u64;
typedef __uint128_t u128;
typedef long double ld;

static u64 X, R, LS;
static int C;
static int np;
static u64 *P;
static u64 *bits;
static unsigned *bc;
static u64 *Lg;
static ld *G;
static u64 nodes, leaves, phicalls;

#define S0 6
static u64 Qs[S0 + 1];
static unsigned *wt[S0 + 1];
static u64 wphi[S0 + 1];

static u64 isqrt(u64 n) {
  u64 r = (u64)sqrtl((ld)n);
  while ((u128)r * r > n) r--;
  while ((u128)(r + 1) * (r + 1) <= n) r++;
  return r;
}

static inline u64 PI(u64 v) {
  if (v <= LS) {
    u64 sh = v & 63;
    u64 m = sh == 63 ? ~(u64)0 : (((u64)1 << (sh + 1)) - 1);
    return bc[v >> 6] + __builtin_popcountll(bits[v >> 6] & m);
  }
  return Lg[X / v];
}

static void lucy(void) {
  u64 r = R;
  unsigned *lo = malloc((r + 2) * sizeof(unsigned));
  u64 *hi = malloc((r + 2) * sizeof(u64));
  u64 pstart = 2;
  char name[64];
  snprintf(name, sizeof name, "ckpt_%llu.bin", X);
  FILE *f = fopen(name, "rb");
  if (f) {
    u64 ps;
    int ok = fread(&ps, 8, 1, f) == 1;
    ok = ok && fread(lo, 4, r + 2, f) == r + 2;
    ok = ok && fread(hi, 8, r + 2, f) == r + 2;
    if (ok) pstart = ps;
    fclose(f);
  }
  if (pstart == 2) {
    for (u64 i = 1; i <= r; i++) {
      lo[i] = i - 1;
      hi[i] = X / i - 1;
    }
  }
  time_t last = time(0);
  for (u64 p = pstart; p <= r; p++) {
    if (lo[p] == lo[p - 1]) continue;
    u64 pc = lo[p - 1];
    u64 p2 = p * p;
    u64 lim = r < X / p2 ? r : X / p2;
    u64 i = 1;
    u64 b = r / p;
    for (; i <= lim && i <= b; i++) {
      u64 ip = i * p;
      hi[i] -= hi[ip] - pc;
    }
    for (; i <= lim; i++) {
      hi[i] -= lo[X / (i * p)] - pc;
    }
    for (u64 v = r; v >= p2; v--) lo[v] -= lo[v / p] - pc;
    if (time(0) - last >= 120) {
      char tmp[80];
      snprintf(tmp, sizeof tmp, "%s.tmp", name);
      FILE *g = fopen(tmp, "wb");
      u64 nx = p + 1;
      fwrite(&nx, 8, 1, g);
      fwrite(lo, 4, r + 2, g);
      fwrite(hi, 8, r + 2, g);
      fclose(g);
      rename(tmp, name);
      last = time(0);
    }
  }
  Lg = hi;
  free(lo);
}

static void init(void) {
  R = isqrt(X);
  LS = isqrt((u64)8 * X) + 100;
  if (LS < 1000) LS = 1000;
  u64 nw = (LS >> 6) + 2;
  bits = calloc(nw, sizeof(u64));
  bc = malloc(nw * sizeof(unsigned));
  {
    u64 SL = R + 2000;
    char *s = calloc(SL + 1, 1);
    P = malloc((SL / 2 + 100) * sizeof(u64));
    np = 0;
    for (u64 i = 2; i <= SL; i++) {
      if (!s[i]) {
        P[np++] = i;
        for (u64 j = i * i; j <= SL; j += i) s[j] = 1;
      }
    }
    free(s);
  }
  {
    char *s = calloc(LS + 1, 1);
    for (u64 i = 2; i * i <= LS; i++)
      if (!s[i]) for (u64 j = i * i; j <= LS; j += i) s[j] = 1;
    for (u64 i = 2; i <= LS; i++) if (!s[i]) bits[i >> 6] |= (u64)1 << (i & 63);
    free(s);
  }
  unsigned acc = 0;
  for (u64 w = 0; w < nw; w++) {
    bc[w] = acc;
    acc += __builtin_popcountll(bits[w]);
  }
  G = malloc((np + 2) * sizeof(ld));
  G[0] = 1;
  for (int i = 0; i < np; i++) G[i + 1] = G[i] * (ld)P[i] / (ld)(P[i] - 1);
  Qs[0] = 1;
  for (int k = 1; k <= S0; k++) Qs[k] = Qs[k - 1] * P[k - 1];
  for (int k = 1; k <= S0; k++) {
    u64 Q = Qs[k];
    wt[k] = malloc(Q * sizeof(unsigned));
    unsigned cnt = 0;
    for (u64 r = 0; r < Q; r++) {
      int ok = 1;
      if (r == 0) ok = 0;
      else for (int t = 0; t < k; t++) if (r % P[t] == 0) { ok = 0; break; }
      cnt += ok;
      wt[k][r] = cnt;
    }
    wphi[k] = wt[k][Q - 1];
  }
  if (X > LS) lucy();
}

static u64 phi(u64 y, int s) {
  if (s == 0) return y;
  if (y == 0) return 0;
  if (s <= S0) {
    u64 Q = Qs[s];
    return (y / Q) * wphi[s] + wt[s][y % Q];
  }
  if (y < P[s]) return 1;
  if ((u128)P[s] * P[s] > y) return PI(y) - s + 1;
  phicalls++;
  u64 res = phi(y, S0);
  int t = S0;
  for (; t < s; t++) {
    u64 pt = P[t];
    if ((u128)pt * pt > y) break;
    res -= phi(y / pt, t);
  }
  if (t < s) {
    u64 top = PI(y);
    int hiT = (int)top;
    if (hiT > s) hiT = s;
    if (hiT > t) res -= (u64)(hiT - t);
  }
  return res;
}

static int ubound_ok(ld r, u64 y, int j) {
  u64 prod = 1;
  int k = 0;
  for (;;) {
    if (j + k >= np) {
      fprintf(stderr, "prime table exhausted\n");
      exit(1);
    }
    if ((u128)prod * P[j + k] > y) break;
    prod *= P[j + k];
    k++;
  }
  ld U = G[j + k] / G[j];
  return r * U > (ld)C * (1.0L - 1e-12L);
}

static u64 F(u64 a, u64 sa, int i) {
  nodes++;
  u64 y = X / a;
  if ((u128)sa > (u128)C * a) {
    leaves++;
    return phi(y, i);
  }
  if ((u128)sa == (u128)C * a) {
    leaves++;
    return phi(y, i) - 1;
  }
  u64 total = 0;
  u64 sq = isqrt(y);
  ld r = (ld)sa / (ld)a;
  for (int j = i; j < np && P[j] <= sq; j++) {
    u64 p = P[j];
    if (!ubound_ok(r, y, j)) break;
    u64 pe = 1, spe = 1;
    for (;;) {
      if ((u128)pe * p > y) break;
      pe *= p;
      spe += pe;
      total += F(a * pe, sa * spe, j + 1);
    }
  }
  u64 d = (u64)((u128)C * a - sa);
  u64 hi = (sa - 1) / d;
  if (hi > y) hi = y;
  u64 lo = sq;
  if (i > 0 && P[i] - 1 > lo) lo = P[i] - 1;
  if (hi > lo) {
    if (hi > LS && hi != y) { fprintf(stderr, "range\n"); exit(1); }
    total += PI(hi) - PI(lo);
  }
  return total;
}

int main(int argc, char **argv) {
  if (argc < 3) {
    fprintf(stderr, "usage: %s x c:i0 [c:i0 ...]\n", argv[0]);
    return 1;
  }
  X = strtoull(argv[1], 0, 10);
  if (X < 1 || X > 2000000000000000000ULL) {
    fprintf(stderr, "x out of range\n");
    return 1;
  }
  clock_t t0 = clock();
  init();
  double t1 = (double)(clock() - t0) / CLOCKS_PER_SEC;
  for (int q = 2; q < argc; q++) {
    int cc, ii;
    int bad = sscanf(argv[q], "%d:%d", &cc, &ii) != 2;
    bad = bad || cc < 2 || cc > 8 || ii < 0 || ii >= np;
    bad = bad || (ii > 0 && P[ii] > R);
    if (bad) {
      fprintf(stderr, "bad argument %s\n", argv[q]);
      return 1;
    }
    C = cc;
    nodes = leaves = phicalls = 0;
    clock_t t3 = clock();
    u64 res = F(1, 1, ii);
    double t4 = (double)(clock() - t3) / CLOCKS_PER_SEC;
    printf("x=%llu c=%d i0=%d count=%llu ", X, C, ii, res);
    printf("nodes=%llu leaves=%llu ", nodes, leaves);
    printf("phicalls=%llu init=%.2f tree=%.2f\n", phicalls, t1, t4);
    fflush(stdout);
  }
  return 0;
}

\end{verbatim}
\endgroup

% ============================================================

\end{document}